\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\leansource}[3]{%
  T.-A. Vu-Le, \emph{#1}, Lean~4 formalization of #2 (2026).
  \newline\url{#3}.}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eit}{\operatorname{EIT}}
\newcommand{\pc}{p_{\mathrm c}}
\newcommand{\pe}{p_{\mathrm{EIT}}}
\newcommand{\ps}{p_{\pm}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cP}{\mathcal P}

\newcommand{\norm}[1]{\lVert #1\rVert_1}

\hypersetup{
  pdftitle={Exponential intersection tails above the bond percolation threshold},
  pdfauthor={Formal Network Science},
  pdfsubject={Durrett's question on exponential intersection tails above the percolation threshold},
  pdfkeywords={Exponential intersection tails, bond percolation, second moment method, nonbacktracking walk}
}

\title[Intersection tails and percolation]{Exponential intersection tails\\above the bond percolation threshold}
\author{Formal Network Science}
\date{}

\begin{document}

\begin{abstract}
Benjamini, Pemantle and Peres recorded a question of Durrett
about bond percolation on $\mathbb Z^d$. For every rate
$\theta$ above the critical probability and below one, can
we choose a law on paths from the origin to infinity so that
two independent samples share at least $k$ distinct edges with
probability $O(\theta^k)$? No. In every dimension $d\ge3$
the infimum of achievable rates strictly exceeds the critical
probability.

Detours around a square let us change the probabilities at a
junction and make connections less likely. Reweighting the
path indicators preserves their means and pairwise products
in expectation, so the second moment test misses the change.

The gap has order $d^{-3}$ in high dimensions even for signed
weights on simple paths to a sphere. Among infinite connected
vertex-transitive graphs of finite degree with critical probability
below one, only trees have zero gap.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

On the infinite grid $\Z^d$, a road joins each pair of
nearest neighbors. Each road is open independently with
probability $p$. Below the \emph{percolation threshold} $\pc$,
the chance of an open route from the origin to infinity is zero.
Above it, that chance is positive.

One way to prove that $p$ is large enough is to propose routes
before seeing which roads are open. A single closure can block
many routes that share a long stretch. How often do two randomly
chosen routes share many roads?

Choose a probability law on paths from the origin to infinity.
Let $I(P,Q)$ count the distinct edges used by both paths, ignoring
direction. The law has \emph{exponential intersection tails} at
rate $\theta$, written $\eit(\theta)$, if independent samples
$P,Q$ satisfy
\[
 \PP(I(P,Q)\ge k)\le C\theta^k\qquad(k\ge0)
\]
for some finite $C$ and $0<\theta<1$. For example, at
$\theta=1/2$ the upper bound halves with each additional shared
road. Such a law proves percolation for every $p>\theta$ by the
second moment method~\cite[Proposition~1.2]{BPP}.

Benjamini, Pemantle and Peres~\cite[Section~5, Question~2]{BPP}
recorded a question of Rick Durrett in 1998. For $d\ge3$, can one
find a law for every $\theta$ strictly between $\pc$ and one?
The choice of law may depend on $\theta$.

\subsection{The answer}

No. There is a range of opening probabilities for which the
grid has a positive chance of an infinite open route, but no
law on proposed routes makes their intersections rare enough.
Write $\pe$ for the infimum of the achievable rates, with
value one if there are none.

\begin{mainanswer}
On $\Z^d$ in every dimension $d\ge3$, we have $\pc<\pe<1$.
\end{mainanswer}

Take any $\theta$ strictly between $\pc$ and $\pe$.
By definition of the infimum no path law has $\eit(\theta)$.
The obstruction comes from local detours. A square can offer
two ways through a junction, but a route needs only one of
them. This distinction lets us make connections less likely
while keeping the moments used to test pairs of routes.

\subsection{Extensions}

What if one asks only for simple paths to a finite distance,
stops them when they first reach it and chooses new weights
for every distance? One can even allow negative
weights in a linear combination of the indicators of open paths.
Give each open path a score equal to the reciprocal of its
chance of being open and each blocked path a score of zero.
If the weights sum to one, the weighted score has mean one.
The \emph{second moment} is the mean of its square. Let $\ps$
be the infimum of the values of $p$ for which this second moment
can be kept bounded as the distance grows, as defined in
Section~\ref{sec:weights}.

\begin{extension}[Signed path weights, Section~\ref{sec:detours}]\label{ext:signed}
Suppose $0<\pc<1$ on an infinite connected simple graph of
bounded degree. If any two neighbors of a vertex can be joined
while avoiding that vertex in a uniformly bounded number of
steps, then $\pc<\ps\le\pe$. On $\Z^3$ one has
$\ps\ge\pc+10^{-6}$.
\end{extension}

The lattice allows these short detours around a blocked junction.
Even with cancellations and a separate choice at each distance,
the weighted path method cannot certify the whole percolating
region. The restriction here is to linear combinations of path
indicators.

In high dimension there are many ways to bypass a blocked
road. Does this make the loss from the path method negligible
compared with the first correction to the threshold on a tree?

\begin{extension}[Size of the gap, Section~\ref{sec:high}]\label{ext:scale}
As $d\to\infty$ on $\Z^d$,
\[
 \pe-\pc=\Theta(d^{-3}),\qquad \ps-\pc=\Theta(d^{-3}).
\]
\end{extension}

Both differences lie between positive constant multiples of
$1/d^3$ for large $d$. The lower bound limits every choice of
routes. The upper bound comes from actually constructing routes
with sufficiently few shared edges.

Which graphs allow the method to reach the true threshold?
A square supplies the local detour on the grid, but the
question makes sense even when the shortest cycle is long.

A graph is \emph{vertex-transitive} if a symmetry of the graph
can take any vertex to any other. A tree is a connected graph
without cycles.

\begin{extension}[When the method is exact, Section~\ref{sec:cut}]\label{ext:trees}
On an infinite connected vertex-transitive graph of finite
degree with $\pc<1$, the equalities $\pe=\pc$ and $\ps=\pc$
are each equivalent to the graph being a tree.
\end{extension}

On a tree, two simple routes that separate cannot meet again.
Among these symmetric graphs, the presence of even one cycle
forces a strict gap. This answers the related question in
\cite[Section~5]{BPP} for transient Cayley graphs with $\pc<1$.

\subsection{Prior work}

Benjamini, Pemantle and Peres~\cite[Theorem~1.3 and the
preceding discussion]{BPP} give $\pe<1$ on $\Z^d$ for $d\ge3$.
The issue is how far below one the rate can be taken.
Write $D=2d$ for the number of neighbors of a lattice vertex.

Cox and Durrett \cite{CD} used path intersections to bound the
oriented percolation threshold. For unoriented paths a useful
comparison is implicit in Kesten's proof of the high-dimensional
asymptotic for site percolation
\cite[Section~2, equations (2.1), (2.8), (2.44), (2.47)]{Kesten}.
His paths take a positive step in a reserved set of coordinates
at regular intervals, moving freely on the other coordinates
between those steps. At
\[
 p=D^{-1}\big(1+C(\log\log d)^2/\log d\big)
\]
he bounds $\E p^{-J}$ uniformly in the length, where $J$ sums over
vertices the smaller of the two visit counts, excluding time zero.
Since the degree in the common edge set at a vertex is at most
twice its visit count in either path, including time zero, $I\le J+1$.
The laws are restrictions of a single infinite path law.
Monotone convergence thus gives $\pe\le p$.

On trees the method is sharp by the energy
criterion of Lyons \cite{Lyons}, as observed in \cite{BPP}.
See also \cite[Sections~5.5 and~5.6]{LP}. Indeed the uniform ray on the
$D$-regular tree gives
$\PP(I\ge k)=1/[D(D-1)^{k-1}]$ for $k\ge1$, and the branching
process criterion gives $\pc=1/(D-1)$ for $D\ge3$.
Hoffman \cite[Theorem~1.3]{Hof} exhibits a graph with transient
percolation clusters and no exponential intersection tails.
Benjamini and Schramm \cite[Theorem~1.2]{BS} give exponential
tails for an oriented walk on the Heisenberg group.
Gu, Hutchcroft and Li \cite[Proposition~10.20]{GHL} use an
intersection estimate for oriented routes on a coarse lattice to
study transport in slightly supercritical percolation. A rate
below one suffices there. Here we seek the optimal exponent for
the original lattice edges.

The local argument compares changes in connection probability
as in the theory of enhancements~\cite{BBR}. We reweight the
variables associated with paths. Limited independence
conditions~\cite{BGP} instead constrain the distribution of
the percolation variables themselves.

\subsection{Proof strategy}

Stop paths when they leave a finite region. An intersection
bound would keep a certain second moment bounded as the region
grows. We construct a different random experiment in which
the same second moment is realized by a variable of mean one
that vanishes unless a connection occurs. We make that connection
as rare as it would be below the percolation threshold. A variable
that is usually zero must sometimes be large to keep its mean
equal to one. Its second moment must therefore grow.

Section~\ref{sec:proof} carries out the construction on the grid.
At one vertex we change the probabilities of opening pairs and
triples of incident edges. A detour around a square makes the
connection less likely, while a compensating weight preserves
the mean product for each pair of paths.
Section~\ref{sec:detours} treats
general bounded detours and quantifies the change in dimension
three. Section~\ref{sec:high} uses visible square detours for
the lower bound in high dimensions. For the upper bound it joins
long pieces of random walk that never immediately retrace a step.
Finally, Section~\ref{sec:cut} separates a transitive graph at
vertices whose removal disconnects it and studies the cycles
inside the resulting pieces.

\section{Proof of the main theorem}\label{sec:proof}

We show that a sufficiently fast decay of intersection tails
would force a positive chance of escape below $\pc$. The proof uses a
finite region at a time, so the comparison can be made before
taking any infinite-volume limit.

\subsection{From intersections to a second moment}\label{sec:weights}
Let $G$ be an infinite connected simple graph of bounded degree
with root $o$. Write $\pc$ for the infimum of parameters giving a positive
probability of an infinite open cluster at $o$, with default
value one. We use Borel laws on paths starting at $o$ that
visit each vertex only finitely often. The infimum $\pe$ is
independent of $o$ since prepending a fixed finite path adds at
most its length to $I$. Equivalently, $\pe$ is the infimum of
$p\in(0,1)$ for which some such law gives $\E p^{-I}<\infty$,
by Markov's inequality in one direction and summation for
$p>\theta$ in the other. Write $B_n$ for the ball of radius $n$.

Let $S_n$ be the sphere of radius $n$ about $o$, $\pi_n(p)$ the
probability of an open connection from $o$ to $S_n$ in independent
bond percolation of density $p$, and $\cP_n$ the finite set of simple
paths from $o$ stopped at their first visit to $S_n$. Take
$a\in\mathbb R^{\cP_n}$ with $\sum_{P}a_P=1$. In the ordinary
percolation model at $p$ the statistic
\[
 \sum_{P\in\cP_n} a_P\,p^{-|E(P)|}\ind_{\{P\text{ open}\}}
\]
has mean one and second moment
\[
 \cE_p(a)=\sum_{P,Q\in\cP_n} a_P a_Q\,p^{-I(P,Q)} .
\]
Thus $1/\cE_p(a)$ is a lower bound on $\pi_n(p)$ by
Cauchy--Schwarz. How close to $\pc$ can one get a uniform positive
bound this way, even choosing the coefficients afresh at every $n$?
Write $\ps$ for the infimum of $p\in(0,1)$ with
$\sup_{n\ge2}\inf_{a:\,\sum a_P=1}\cE_p(a)<\infty$, again with
default value one. This is a threshold since
\begin{equation}\label{eq:mono}
 \cE_p(a)=\sum_{F\subseteq E(B_n)}(p^{-1}-1)^{|F|}
           \left(\sum_{P:\,F\subseteq E(P)}a_P\right)^2
\end{equation}
by expanding the product over the common edges in the ball $B_n$.
In particular $\pc\le\ps\le\pe$. For the last inequality,
stop each sample at $S_n$ and erase its loops. These operations
only delete edges, so the resulting probability vectors have
energy bounded by the original exponential moment.

\subsection{Changing the law at one vertex}\label{sec:star}
In $B_n$ take $o$ and the vertices of $S_n$ as terminals.
A star is a set of ports at a vertex, one for each incident edge
under its control. A bond is open when every port controlling it
is open. For the lattice proof we use a single port at the even
endpoint of each bond. In Section~\ref{sec:detours} we use a port
at each end. At a terminal the controlled ports are initially
open deterministically.

\subsection{Pair and triple weights}
Consider a star with $m\ge3$ ports. In the product law of parameter
$t\in(0,1)$ a specified set $S$ of $k$ open ports, all other ports
closed, has mass
\[
 A_k=t^k(1-t)^{m-k}.
\]
Assign a number $h_F\ge0$ to each triple $F$ of ports. Set
$\lambda=t/(1-t)$ and
\begin{equation}\label{eq:change}
 s_S=
 \begin{cases}
   1+h_S & |S|=3,\\
   1-\lambda\sum_{F\supset S}h_F & |S|=2,\\
   1 & \text{otherwise},
 \end{cases}
 \qquad
 W(S)=A_{|S|}s_S^2\quad(S\ne\emptyset).
\end{equation}
Give the remaining mass to $\emptyset$. We use only choices with
$s_S>0$ and $W(\emptyset)>0$. For a two-element set $e$ of
ports write
\[
 Y_e(S)=\frac{\ind_{\{e\subseteq S\}}}{t^2 s_S}.
\]
A path missing the star uses the constant one.

\begin{lemma}\label{lem:gram}
For any two pairs $e,f$,
\[
 \E_W Y_e=1,\qquad \E_W(Y_eY_f)=t^{-|e\cap f|}.
\]
\end{lemma}
\begin{proof}
Multiplication by $Y_e$ leaves a single factor $s_S$ on sets
containing $e$. The difference from the product-law mean is
$t^{-2}(A_3-\lambda A_2)\sum_{F\supset e}h_F=0$.
In the product of two variables the factors $s_S$ cancel altogether.
The remaining sum is $t^{|e\cup f|}/t^4$.
\end{proof}

\subsection{Connecting two colors}
Delete the vertex of the star, leaving all other states fixed.
If there is already a terminal connection from $o$ to $S_n$,
the effect of changing the star is zero. Otherwise color the
vertices connected to $o$ red and those connected to $S_n$ blue.
Other vertices are neutral. A port at the deleted vertex takes
the color of its neighbor if the opposite port is open, or if no
opposite port is required. Other ports are neutral. Let $a,b$
be the numbers of red and blue ports, respectively, with both
set to zero in the case of an existing connection.

Write $M=ab$. A change is possible only on an \emph{active}
exterior, meaning $M>0$. In that case a terminal connection occurs
exactly when the star opens ports of both colors. This follows by
taking a simple connecting path, and conversely by joining the
paths of the two colors. Call any set of ports meeting both colors
connecting. Let $m_F$ count the connecting pairs in $F$. A connecting
triple has $m_F=1$ if it contains a neutral port and $m_F=2$
otherwise. There are $M$ connecting pairs and
$M(a+b-2)/2$ triples with $m_F=2$, by marking a connecting pair
and a further colored port.

\begin{lemma}\label{lem:delta}
Write $\Delta$ for the change in the conditional connection probability
from the product law at $t$ to $W$. Then
\begin{align}
 \frac{\Delta}{A_3}
  &=\sum_{F:m_F>0}\big[-2(m_F-1)h_F+h_F^2\big]
    +\lambda\sum_{e\ \mathrm{connecting}}
      \left(\sum_{F\supset e}h_F\right)^2,\label{eq:delta}\\
  &\le -2\sum_{F:m_F=2} h_F
    +[1+2(m-2)\lambda]\sum_{F:m_F>0}h_F^2.\label{eq:loss}
\end{align}
For $h_F=\varepsilon$ constant this gives the identity
\begin{equation}\label{eq:flat}
 \frac{\Delta}{A_3}
 =M\big[(m-2)(1+(m-2)\lambda)\varepsilon^2
          -(a+b-2)(\varepsilon+\varepsilon^2/2)\big].
\end{equation}
Moving first from a product parameter $r$ to $t\ge r$ costs
at most $2Mt(t-r)$ in connection probability.
\end{lemma}
\begin{proof}
Only connecting pairs and triples contribute to the difference.
Expand $s_S^2-1$ in \eqref{eq:change}, use $A_2\lambda=A_3$
and collect the linear terms by triple. This gives \eqref{eq:delta}.
Cauchy--Schwarz on each sum over $m-2$ triples, followed by
$m_F\le2$, gives \eqref{eq:loss}. There are
$M(m-2)-M(a+b-2)/2$ connecting triples because summing $m_F$
gives $M(m-2)$. Substitution proves \eqref{eq:flat}.
On an active exterior the independent connection probability at $u$ is
\begin{equation}\label{eq:J}
 J_{a,b}(u)=(1-(1-u)^a)(1-(1-u)^b).
\end{equation}
Its derivative lies between zero and $2Mu$ since
$1-(1-u)^a\le au$, and likewise for $b$. This proves the cost bound.
\end{proof}

\subsection{A comparison using parity}
\label{sec:parity}
Consider the perturbation $A_{|S|}-s(-1)^{|S|}$ for small $s>0$. On a cylinder
that leaves even one port unspecified, the parity correction sums
to zero by pairing opposite states of that port. On an active
exterior the connection probability is
$J_{a,b}(t)-s\ind_{\{a+b=m\}}$, by inclusion and exclusion on the
two colors. This saves mass only when every port is colored.
If such exteriors have conditional probability bounded below
given activity, a small increase in the product parameter is
affordable by the derivative bound. For two traversals the union of
their prescribed pairs has size at most four. The probability of
opening that union is unchanged for $m\ge5$, and can only decrease
for $m=4$. Thus normalized open-path indicators can give an upper
bound on the second moment of a nonnegative mixture in this range.
The direction reverses when the union fills a three-port star.
Moreover an entrywise upper bound is insufficient for signed
mixtures. Equation~\eqref{eq:change} gives exact inner products
and works already at $m=3$.

\subsection{Realizing a kernel on a rare event}
For a simple stopped path use the product of its local variables.
Independence gives mean one and multiplies the local inner products.
The following device handles deterministic terminal ports and stretches
of degree two, where the product can fall short of the target kernel.
An entrywise upper bound alone would be inadequate for signed $a$.

\begin{lemma}\label{lem:transfer}
Suppose $Y_P$ have mean one and vanish off an event $A$.
Each $P\in\cP_n$ uses a set $\mathcal C_P$ of pieces of lengths
$j_c\ge1$, with
\[
 I(P,Q)=\sum_{c\in\mathcal C_P\cap\mathcal C_Q}j_c,\qquad
 \E(Y_PY_Q)=\prod_{c\in\mathcal C_P\cap\mathcal C_Q} B_c .
\]
If $0<B_cT^{j_c}\le1$ for every piece, then
$\cE_T(a)\PP(A)\ge1$ for every real $a$ of sum one.
\end{lemma}
\begin{proof}
Take independent Bernoulli variables $Z_c$ of parameters
$b_c=B_cT^{j_c}$, independent also of the $Y_P$ and $A$.
Put $V_P=Y_P\prod_{c\in\mathcal C_P}(Z_c/b_c)$.
Then $\E V_P=1$ and
\[
 \E(V_PV_Q)=\prod_{c\in\mathcal C_P\cap\mathcal C_Q} B_c/b_c
            =T^{-I(P,Q)}.
\]
Apply Cauchy--Schwarz to
$1=\E[\ind_A\sum_P a_P V_P]$.
\end{proof}

\subsection{A finite criterion with one port per bond}
There is a useful version for bipartite graphs in which a bond
has just its black endpoint as a random port. It allows arbitrary
finite regions and paths specified by the sets of incidences they
use, without recording their order.

Let $U_x$ be the finite set of white neighbors of each of finitely
many black vertices $x$. The open subset $X_x\subseteq U_x$
joins all its members. For terminal sets $A,Z$ of white vertices
call a family $X=(X_x)$ \emph{crossing} if every union of its
components containing $A$ meets $Z$. Equivalently some member of
$A$ is connected to some member of $Z$. Write $\Pi(r)$ for this
probability with all incidences independent of density $r$.
A trace $P$ is a crossing family with each $P_x$ empty or of
size two. Allow arbitrary extra finite edge sets $E_P$ on a
separate ground set and count
\[
 I(P,Q)=\sum_x|P_x\cap Q_x|+|E_P\cap E_Q|.
\]
Use the same energy formula on any finite indexed family of traces.

\begin{proposition}\label{prop:square}
Fix $D\ge3$ and $p\in(0,1)$. There exist $0<r<p<t<1$ such
that $\Pi(r)\cE_t(a)\ge1$ for all such systems and signed
coefficients of sum one under the following conditions.
\begin{enumerate}
\item $3\le|U_x|\le D$ for all $x$.
\item For distinct $w,z\in U_x$ there is $y\in U_x\setminus\{w,z\}$
with $y\in A\cup Z$ or with $w,y\in U_u$ for some $u\ne x$.
\end{enumerate}
\end{proposition}
\begin{proof}
Place $r<p<t$ in a fixed compact subinterval of $(0,1)$
containing $p$ in its interior. Switch the stars one by one
from the product law at $r$ to \eqref{eq:change} at $t$ with
$h_F=\varepsilon$. For all sufficiently small
$\varepsilon\ge0$ every atom of either law has mass at least
$\kappa>0$, uniformly for $3\le m\le D$. This follows by
continuity from strict positivity at $\varepsilon=0$, including
the empty atom. The factors $s_S$ remain positive too.

For the next star use the red and blue components attached to
$A$ and $Z$ in its absence. Call an active exterior rich
if it has at least three colored ports. For fixed red $w$ and blue
$z$ use the $y$ in the hypothesis. If it is neutral, in the star
$u$ open the port to $y$ and, if that star touches no blue component,
open the port to $w$ as well. This preserves separation and colors
$y$. Conditional on all other exterior states the rich event
therefore has probability at least the atom bound $\kappa$ if the
given red and blue pair is possible. For $y\in A\cup Z$ the
exterior is rich already. Summing over ordered pairs gives
\[
 \kappa\PP(\text{active})\le D^2\PP(\text{rich}).
\]
On a rich exterior $M(a+b-2)\ge1$, and $M\le D^2$ on every
exterior. Since $A_3$ is uniformly bounded below,
\eqref{eq:flat} and \eqref{eq:J} bound the mean change by
\[
 \PP(\text{active})\big(C_1(t-r)+C_2\varepsilon^2
                        -c_1\varepsilon\big)
\]
with positive constants depending only on $p,D$ and the chosen
interval. Fix $\varepsilon>0$ small and then $r,t$ close enough
to $p$ that the bracket is negative. The crossing probability
after all switches is at most $\Pi(r)$.
Every trace product has mean one, vanishes off the crossing event
and charges $t^{-1}$ for each common incidence. Lemma~\ref{lem:transfer}
handles the extra edges at unit cost before correction.
\end{proof}

\subsection{Applying the comparison to the lattice}\label{sec:grid}

Let $N$ be a finite symmetric set of size $D\ge4$ in
an additive abelian group. Join black $x$ to white $x+a$ for
$a\in N$, using separate copies of the group. Take a finite set
$\Lambda$ of black vertices excluding the source $0$.
The internal stars have $U_x=x+N$ for $x\in\Lambda$.
The source ports are $A=N$. Exit bonds join white vertices in
$A\cup\bigcup_{x\in\Lambda}U_x$ to black vertices outside
$\Lambda\cup\{0\}$, and $Z$ consists of their white endpoints.
For $w=x+a,\ z=x+b$ choose $c\in N\setminus\{a,b,-a\}$
and put $y=x+c$. The black vertex $u=x+a+c\ne x$ is adjacent
to $w,y$, so either it supplies the required star or $y\in A\cup Z$.

Let $\Pi_\Lambda^{\rm bond}(r)$ include independent sampling of
the source and exit bonds. Any successful crossing before this
sampling needs just one source and one exit bond on a chosen witness.
Thus
\begin{equation}\label{eq:abelian}
 r^2\le\Pi_\Lambda^{\rm bond}(r)\cE_t(a).
\end{equation}
If $\inf_\Lambda\Pi_\Lambda^{\rm bond}(r)=0$ at every $0<r<p$,
then for each $0<\theta<t$ and finite $K>0$ some finite region
excludes every probability vector with
$\PP(I\ge k)\le K\theta^k$ for all $k$, since that bound gives
$\cE_t\le K/(1-\theta/t)$.

For the signed coordinate directions in $\Z^d$, the component of
the source is the usual lattice, with the even coordinate sums
black. The event counted by $\Pi_\Lambda^{\rm bond}(r)$ is that
the cluster of the source meets a black vertex outside
$\Lambda\cup\{0\}$. An infinite cluster meets every such exterior,
by local finiteness. Along an exhaustion by finite black regions,
every finite cluster eventually misses the exterior. Hence
$\inf_\Lambda\Pi_\Lambda^{\rm bond}(r)$ is the probability of an
infinite root cluster. The obstruction applies at $p=\pc$.

In fact the obstruction works for paths of infinite range, even
with infinitely many returns to the origin. Record at each black
vertex in $\Lambda$ the set of all incidences used by the path.
These sets are crossing, as seen by following the path to its first
exterior black vertex. Thin them to a trace one star at a time.
Delete the star if crossing survives. Otherwise retain just the
two ports on a witness, one of each color in the deleted graph.
This only removes edges. The observation takes finitely many
values, with measurable fibers since visiting an edge is a
countable union of cylinder events. Fix the thinning for each value.
Independent samples then induce a law on traces with the same tail
bound, taking the extra sets empty. Indeed the coloring identifies
each observed incidence with a distinct unoriented edge. This
contradicts the obstruction for $\theta<t$.

To conclude, take $p=\pc$ and $D=2d$. We have
$0<\pc<1$ by the nonbacktracking path count and comparison
with the square lattice~\cite{BR}. Proposition~\ref{prop:square}
then gives a single $t>\pc$, independent of the finite region.
The contradiction excludes every $\theta<t$, so $\pe\ge t>\pc$.
Together with $\pe<1$ from~\cite{BPP}, this proves the main
theorem.

\section{Signed weights and short detours}\label{sec:detours}
The grid proof used squares to supply a third colored port.
For Theorem~\ref{ext:signed} we allow longer detours, and we
must also account for strings of degree-two vertices.

Say $G$ has \emph{bounded detours} if for some $L<\infty$, any two
neighbors of any vertex $x$ can be joined in $G-\{x\}$ by a path
of length at most $L$.

\begin{theorem}\label{thm:signed}
If $0<\pc<1$ and $G$ has bounded detours, there are
$0<q<\pc<T<1$ such that for all $n\ge2$ and real $a$ of sum one
on $\cP_n$,
\begin{equation}\label{eq:finite}
 \cE_T(a)\ge q/\pi_n(q).
\end{equation}
On $\Z^d$ for $D=2d$ sufficiently large, one can take
$q=\pc-cD^{-3}$ and $T=\pc+cD^{-3}$ for some absolute $c>0$
if the numerator in \eqref{eq:finite} is replaced by $q^2$.
\end{theorem}

Since $\pi_n(q)\to0$, \eqref{eq:mono} gives $\ps\ge T$.
On transitive graphs the lower bound on the energy grows at least
exponentially in $n$ by subcritical sharpness
\cite[Theorem~1.1]{DCT}. For probability laws the same bound holds
for paths with repetitions, by stopping and erasing loops.
The signed assertion concerns the particular linear span above.
It imposes no restriction on second moments of arbitrary functions
of the configuration.

Every transitive graph without a cut vertex has bounded detours,
by transporting the paths around one vertex. For $\Z^d$, $d\ge2$,
one may take $L=4$, by using a square for neighbors on distinct
axes and an intermediate neighbor for opposite vertices.

The bounded-detour estimate follows below. We prove the
large-$D$ refinement of Theorem~\ref{thm:signed} in
Section~\ref{sec:quantitative}.

\subsection{The comparison at a vertex}

We prove \eqref{eq:finite}. Let $D$ bound the degrees and $L$
the lengths of the detours. There are no leaves, since otherwise
a leaf and a different neighbor of its parent could not be joined
after deleting the parent. Put $\rho=\sqrt{\pc}$. Use both endpoint
ports on every bond. Independently at the nonterminal vertices,
start with product stars of parameter $r<\rho$. One at a time,
switch the stars of degree at least three to \eqref{eq:change}
at $t>\rho$ with $h_F=\varepsilon$. Degree-two stars retain their
product law at $r$.

Fix a compact interval inside $(0,1)$ about $\rho$. For $r,t$
in this interval and $\varepsilon\in[0,\varepsilon_0]$ with
$\varepsilon_0>0$ sufficiently small, every atom at any stage
has mass at least $\kappa>0$, uniformly over $m\le D$. Indeed,
all the weights including the empty mass are continuous, and are
strictly positive at $\varepsilon=0$. The $s_S$ are positive too.

For the next star, at $x$, we claim that
\begin{equation}\label{eq:third}
 \E[M(a+b-2)]\ge c_0\,\E M,
 \qquad c_0>0
\end{equation}
uniformly in $x$, $n$, the order and the parameters in these ranges.
Condition on the stars at distance greater than $L+1$ from $x$.
Every allowed completion of the remaining exterior has probability
at least $\kappa^R$, where $R=\sum_{j=0}^{L+1}D^j$.

If there is any active completion, retain a red and a blue port.
Choose a different neighbor $y$ and open its port facing $x$, an
operation invisible in the deleted graph. If $y$ is neutral, take
a detour from it to the red neighbor, stopping at the first colored
vertex. The segment stays in $B_n$, since an exit would require
first visiting $S_n$, which is blue. Every vertex on the segment is
within distance $L+1$ of $x$. Open both ports of every edge of this
segment. It joins only neutral components to the component of its
last vertex. In particular the two original colors survive and a
third port is colored. On this completion $M(a+b-2)\ge1$, while
always $M\le D^2$. This gives the conditional version of
\eqref{eq:third} with $c_0=\kappa^R/D^2$, and hence the claim.

By \eqref{eq:flat} and \eqref{eq:third} the mean change at the
switch is bounded above by
\[
 \E M\,[\,2t(t-r)+C_0\varepsilon^2-c_1\varepsilon\,]
\]
for fixed $C_0,c_1>0$, since $A_3$ is uniformly bounded below.
Choose $\varepsilon>0$ small and then $t>\rho$ sufficiently close
to $\rho$. Every switch is nonincreasing in connection probability
for all $r<\rho$ sufficiently close to $\rho$.

With $q=r^2$ the initial connection probability is at most
$\pi_n(q)/q$. In fact, choose a simple stopped open path on success
by a fixed rule, and then independently resample the terminal ports
at $r$. The path needs exactly its first and last terminal ports.
It survives with conditional probability $q$, and the resulting
bond law is ordinary percolation at $q$. Thus the connection event
$A$ under the final law satisfies
\begin{equation}\label{eq:detconn}
 \PP(A)\le\pi_n(q)/q .
\end{equation}

To apply Lemma~\ref{lem:transfer}, use Lemma~\ref{lem:gram} on
the switched stars, and the normalized indicator that both ports
are open, with denominator $r^2$, at a traversed degree-two star.
These products vanish off $A$. Split a path at the terminals and
the vertices of degree at least three. The resulting unoriented
chains are the pieces. If paths share an edge, they share its whole
piece since continuation at an internal degree-two vertex is forced.
The ends of any piece used by a simple path are distinct.

A piece of $j\ge2$ edges has length at most $L+1$. To see this,
take a simple detour around one internal vertex joining its two
neighbors. The detour must follow the chain in both directions to
its ends, accounting for $j-2$ edges, and needs at least one more
edge to join those ends. The bound holds for $j=1$ as well.
The cost of a common piece is
\[
 B_c=r^{-2(j-1)}t^{-u_c},\qquad
 u_c=\#\{\text{nonterminal ends of }c\}\le2,
\]
since the inner product at any switched star charges one factor
$t^{-1}$ per common port. Set
\[
 T=\min_{1\le j\le L+1}\big(t^2r^{2(j-1)}\big)^{1/j}.
\]
For fixed $t>\rho$ this exceeds $\pc$ once $r$ is sufficiently
close to $\rho$. Thus $B_cT^j\le1$. Lemma~\ref{lem:transfer}
and \eqref{eq:detconn} prove the first part of
Theorem~\ref{thm:signed}.

\subsection{An explicit bound in dimension three}
\label{sec:three}

A repair with a controlled number of preimages gives an explicit
excluded interval in the dimension singled out by the original
path construction of \cite{BPP}.

\begin{proposition}\label{prop:three}
On $\Z^3$,
\[
 \pc+10^{-6}\le\ps\le\pe .
\]
\end{proposition}
\begin{proof}
Use the black stars of Proposition~\ref{prop:square} with six
ports each. Suppose for each ordered pair $w,z$ of distinct ports
there are at least three choices of $y$ in its second hypothesis.
This holds for the signed coordinate directions by excluding
$a,b,-a$ as above. Set
\[
 \delta=10^{-6},\qquad r=p-\delta,\qquad t=p+\delta,\qquad
 \varepsilon=1/250,\qquad 1/5\le p\le1/2 .
\]
Switch each star from independent sampling at $r$ to the constant
perturbation at $t$. Write $\lambda=t/(1-t)$,
$H=4(1+4\lambda)$ and
\[
 c=\begin{cases}9/10&t\le3/10,\\ 7/10&t>3/10.\end{cases}
\]
At any exterior star divide its law by the independent law of
the same parameter. The minimum of this ratio is at least $c$
times its maximum. Indeed a switched star has ratios
$(1-4\lambda\varepsilon)^2$ on pairs,
$(1+\varepsilon)^2$ on triples and
\[
 1+\lambda^3\big[80\varepsilon-(240\lambda+20)\varepsilon^2\big]
\]
at the empty set, with ratio one elsewhere. Use
$\lambda\le3/7$ or $\lambda\le21/20$, respectively.

Fix the star $x$ to be switched. In its exterior require a red
$w$ and a blue $z$ with no connection. For each eligible $y$ the
probability of this event with $y$ colored is at least $cr^2$
times the probability without that condition. To see this, if
$y$ is neutral, use the repair at $u$ from the proof of
Proposition~\ref{prop:square}. It preserves both required colors
and only adds ports from $\{w,y\}$. If $y$ is already colored,
leave the state unchanged. For fixed data outside $u$ the
preimages of a state $S$ are subsets agreeing off $\{w,y\}$.
Under the independent law at $v=r$ or $t$, their total mass is
at most the mass of $S$ times $v^{-|S\cap\{w,y\}|}$, by summing
over the ports that could have been added. The ratio comparison
gives the claim. For $y\in A\cup Z$ it is immediate.

Sum over ordered red and blue pairs and eligible third ports.
This gives
\begin{equation}\label{eq:ordered}
 \E[M(a+b-2)]\ge 3cr^2\,\E M.
\end{equation}
By Lemma~\ref{lem:delta} the mean change at the switch is at most
\[
 \E M\big[4t\delta-A_3\varepsilon(3cr^2-H\varepsilon)\big]\le0 .
\]
Indeed, $3cr^2-H\varepsilon\ge1/20$, using $r\ge199/1000$,
$H\le11$ for $t\le3/10$ and $r\ge299/1000$, $H\le21$ otherwise.
Also $A_3/t=t^2(1-t)^3\ge1/50$ on $[1/5,51/100]$ by checking
the endpoints and the maximum at $2/5$.

Take $p=\pc$, using the counting bound and \cite{BR}. In $B_n$
use the black vertices other than the terminals as internal stars.
Let $A$ consist of the neighbors of the root and $Z$ consist of
$S_n$ for $n$ odd, or its white neighbors in $B_n$ for $n$ even.
There are still at least three eligible choices of $y$. For $y$
outside the terminal sets, its distance is at most $n-3$ when
$n$ is even, and at most $n-2$ when $n$ is odd. Thus the other
black corner of the square is an internal star, since a neighbor
of the root would be in $A$.
Every simple stopped path gives a trace, with the source bond and
any bond ending at a black terminal as extra edges. These edges
are disjoint from the internal incidences of every trace.
As in \eqref{eq:abelian}, sampling the terminal bonds at $r$
costs at most a factor $r^{-2}$. Hence
$\cE_t(a)\pi_n(r)\ge r^2$, which proves the result.
\end{proof}

The first assertion of Theorem~\ref{thm:signed}, the monotonicity
in \eqref{eq:mono} and Proposition~\ref{prop:three} prove
Theorem~\ref{ext:signed}.

\section{The size of the gap in high dimensions}\label{sec:high}
We prove Theorem~\ref{ext:scale} by bounding the two thresholds
separately. The lower bound applies even to signed coefficients.
For the upper bound we construct a probability law on paths.

\subsection{Bounds on the lattice}
For $D=2d$, the tree bound $1/(D-1)$ gives a useful reference
point for comparing $\pc$ and $\pe$.

\begin{theorem}[Lattice intersection gap]\label{thm:lattice}
On the nearest-neighbor lattice $\Z^d$, $\pc<\pe<1$ for $d\ge3$.
There are absolute constants $c,C>0$ such that for $D=2d$
sufficiently large,
\begin{equation}\label{eq:main}
 \pc+cD^{-3}\le \pe\le\frac1{D-1}+CD^{-3}.
\end{equation}
In particular $\pe-\pc=\Theta(d^{-3})$. In dimension three,
$\pe\ge\pc+10^{-6}$.
\end{theorem}

Counting nonbacktracking paths gives $\pc\ge1/(D-1)$.
The expansion of Hara and Slade \cite{HS}, see also
\cite[Theorem~1.1]{vHS}, gives
\[
 \pc=D^{-1}+D^{-2}+\tfrac72D^{-3}+O(D^{-4}).
\]
Thus the error from using the best intersection tail in place of
$\pc$ has the same order as the first correction to the tree bound.
The proof of \eqref{eq:main} does not require the expansion.

\subsection{An upper bound for path laws}
For ordinary probability laws the upper bound comes from the
following stronger statement.

\begin{theorem}\label{thm:upper}
For $D=2d$ sufficiently large there is a law $\nu$ on infinite
simple paths from the origin in $\Z^d$ and a set $\mathcal G$ of
full $\nu$-measure such that, for $p=(D-1)^{-1}+CD^{-3}$ with an
absolute $C$,
\[
 \sup_{P\in\mathcal G}\int p^{-I(P,Q)}\,d\nu(Q)<\infty .
\]
\end{theorem}

\subsection{A lattice comparison on the scale \texorpdfstring{$D^{-3}$}{D to the power minus three}}
\label{sec:quantitative}

We prove the second part of Theorem~\ref{thm:signed}. Throughout,
$D=2d$ is sufficiently large. Constants in $O(\cdot)$,
$\asymp$ and inequalities denoted by $c,C$ are positive and absolute
unless otherwise indicated. We use only that $D\pc\to1$. This
follows either from \cite{HS} or from Theorem~\ref{thm:upper}
and the bounds $(D-1)^{-1}\le\pc\le\pe$.

Let the origin be black and color the lattice bipartitely. Each
edge has a single port, at its black endpoint. Fix the black
terminal stars open. The gain in \eqref{eq:flat} requires three
colored neighbors. A square detour can supply one, but only at
a price depending on $D$. We use \eqref{eq:change} to concentrate
the gain on triples for which the detour is visible.

\subsubsection{A random choice of stars}
Take parameters
\[
 \delta=\alpha D^{-3},\qquad
 q=\pc-\delta,\quad t=\pc+\delta,\quad r=\pc-K\delta,
\]
with $K>1$ a large absolute constant and $0<\alpha\le1$ to be fixed.
All three densities lie in $[1/(2D),2/D]$. Give each black
nonterminal star independently a fair label, plain or test.
Initially use the product law at $t$ on plain stars and at $r$
on test stars, independently given the labels.

The initial connection probability, averaged over labels, is at
most the one for product stars at $q$ with the same terminal
convention. Indeed \eqref{eq:J} gives
\begin{equation}\label{eq:der}
 cM/D\le J'_{a,b}(v)\le C M/D
 \qquad (1/(2D)\le v\le2/D).
\end{equation}
For the lower bound use $1-(1-v)^b\ge bv(1-v)^{b-1}$
and $a+b\le D$. Thus
$(J_{a,b}(t)+J_{a,b}(r))/2\le J_{a,b}(q)$ for a fixed sufficiently
large $K$, on every active exterior. Replace each mixture by the
product law at $q$ in turn. At that end, resampling the black
terminal stars as in Section~\ref{sec:grid} costs at most
$q^{-2}$ in probability since a simple stopped path uses at most
two terminal bonds. Hence the initial probability is at most
$\pi_n(q)/q^2$.

Expose the labels and all plain stars. For a test star at $x$,
link two distinct nonopposite neighbors $w,y$ if the other black
corner $u=w+y-x$ of their square is a plain nonterminal star whose
open bonds are \emph{exactly} $uw,uy$. In particular, a plain star
can supply a link at at most one test star. Given its two open
bonds there is at most one other black corner. Use the following
weights in \eqref{eq:change} for triples of neighbors of $x$,
with a small parameter $\xi>0$.
\begin{equation}\label{eq:linked}
 h_F=\xi/D+\xi\ind_{\{F\text{ contains a linked pair}\}}.
\end{equation}
In a fixed deterministic ordering of the black nonterminal
vertices switch each test star from product at $r$ to this law
at $t$, leaving the plain stars alone. Conditional on the labels
and plain stars, test stars are independent throughout.

For $\xi$ sufficiently small all $s_S=1+O(\xi)$ since a pair
is contained in $D-2$ triples and $\lambda=O(1/D)$. The mass
of $\emptyset$ changes by $O(\xi)$ and $(1-t)^D$ is bounded
below. Thus every test law, before or after switching, has atom
masses between fixed positive multiples of the product masses at
$t$. For the comparison with $r$ use
$|r-t|=O(D^{-3})$ on at most $D$ factors.
All comparisons are uniform in the exposed data.

\subsubsection{The gain from links}
Consider the next switch, conditioning only on $x$ being a test
star. In the exterior let $L_x$ be the number of connecting triples
containing a linked pair, zero on inactive exteriors. The linked
neighbors are connected in the exterior, so have the same color
or are both neutral. In a connecting triple they must have the
same nonneutral color. Thus all $L_x$ triples have $m_F=2$.
The total number of connecting triples is at most $DM$.
By \eqref{eq:loss} and \eqref{eq:linked},
\begin{equation}\label{eq:saving}
 \Delta/A_3
 \le C\xi^2(M/D+L_x)-\xi M(a+b-2)/D-2\xi L_x.
\end{equation}
We need the next estimate under the exterior law averaged over the
remaining labels and states. No estimate conditional on a fixed
set of plain stars is required.

\begin{lemma}\label{lem:square}
At every switch,
\begin{equation}\label{eq:square}
 \E M\le C\,\E\big[M(a+b-2)+D L_x\big].
\end{equation}
\end{lemma}
\begin{proof}
Only the exteriors with $a=b=1$ need attention. Write $w,z$
for the unique red and blue neighbors of $x$. For each such
exterior choose in turn a neighbor $y$ other than $w,z$ and
the opposite of $w$. There are at least $D-3$ choices. This
neighbor is neutral and hence interior to $B_n$. The black vertex
$u=w+y-x$ lies in $B_n$. It cannot be a terminal, since $uy$
would then be open and $y$ colored.

An exterior consists of the labels and states of all black
nonterminal stars other than $x$. Its mass factors as the product
of the fair label probabilities and the star probabilities at
these states, test laws being evaluated at the specified plain
states. Changing the data of $u$ can affect another factor only
by removing or adding a link supplied by $u$. At most two other
factors can therefore change, each by a bounded ratio by the atom
comparisons. This remains true if the label of $u$ changes.

If $u$ is colored, open $uy$ without changing any other data.
This attaches a neutral component to one color, so $w,z$ retain
their colors and $y$ becomes colored. The mass of the image is at
least $c/D$ times the original mass, by the ratio for opening one
specified bond and the preceding factor comparison. Mark the
ordered triple $(w,z,y)$ in the image. The triple identifies $u$,
so there are at most two preimages for fixed marked image.
Each image permits at most $M(a+b-2)$ such marks.

If $u$ is neutral, make $u$ plain with only $uw,uy$ open. Closing
old bonds at $u$ cannot affect either color since $u$ is neutral.
Opening the specified bonds attaches $y$ to red, preserving $z$
blue. The image has a linked connecting triple $\{w,y,z\}$.
Given this triple in the image, $z$ is its unique blue member and
there are at most two orders for $w,y$. Each order specifies $u$.
For fixed data outside $u$ the sum of the local factors at $u$
over its original labels and states is one, including the fair
label weight. Indeed its possible test law depends only on plain
stars elsewhere. The image factor at $u$ is
$\tfrac12t^2(1-t)^{D-2}\ge c/D^2$. Even though the other affected
stars may vary with the preimage, their product changes by a
uniformly bounded ratio. Thus the sum of preimage masses for
each marked image is at most $CD^2$ times its mass.

Counting the choices of $y$ in the two cases gives
\[
 (D-3)\PP(a=b=1)
 \le CD\,\E[M(a+b-2)]+CD^2\,\E L_x.
\]
On the remaining exteriors $M\le M(a+b-2)$. This proves
\eqref{eq:square}.
\end{proof}

The cost of raising $r$ to $t$, divided by $A_3\asymp D^{-3}$,
is at most $C K\alpha M/D$ by \eqref{eq:der}. Put
$R=M(a+b-2)/D+L_x$. By \eqref{eq:square},
$\E[M/D+L_x]\le C\E R$. Thus the mean total change divided by
$A_3$ is at most
\[
 (C_1K\alpha+C_2\xi^2-\xi)\E R .
\]
Choose $\xi$ small, then $\alpha>0$ small. The change is nonpositive
given that $x$ is a test star, and zero otherwise. Consequently
the final connection probability is at most $\pi_n(q)/q^2$.

\subsubsection{The path variables}
At the black nonterminal vertices use the variables of
Lemma~\ref{lem:gram} for test stars and the same formula with
$s_S=1$ for plain stars. For any path or pair of paths first
integrate the test stars given the labels and plain states.
Their moment factors depend only on the path incidences, not on
the links. Integrating the independent plain stars gives mean one
for each path product and a joint factor $t^{-1}$ per common edge
with black nonterminal endpoint. There is no cost at black
terminals. Apply Lemma~\ref{lem:transfer} with single edges as
pieces, $T=t$, and $B_c=t^{-1}$ or $1$ accordingly. It gives
$\cE_t(a)\ge q^2/\pi_n(q)$, completing Theorem~\ref{thm:signed}.

\subsection{Paths built from nonbacktracking walks}
\label{sec:blocks}

We turn to Theorem~\ref{thm:upper}. A nonbacktracking walk chooses
the first step uniformly among the $D$ signed coordinate directions
and each later step uniformly among the $D-1$ directions excluding
the reverse of its preceding step. A prescribed incoming direction
may impose the exclusion also on the first step. Use height
$H(x)=\sum_{i=1}^d x_i$ and distance $\norm{x-y}$.
The numerical cutoffs below are fixed independently of $D$.

\subsubsection{Short displacements}
For fixed $k\ge1$ the displacement $X_k$ of $k$ nonbacktracking
steps satisfies
\begin{equation}\label{eq:small}
 \PP(X_k=x)\le C_k D^{-(k+\norm{x})/2}.
\end{equation}
The estimate holds uniformly in any incoming direction, and for
independent uniform steps as well. Indeed, after cancellations the
$\norm{x}$ remaining steps are specified up to order. Each canceling
pair has $D$ choices. The possible ways of pairing and ordering
cost a factor depending only on $k$, and any prescribed list has
probability at most $(D-1)^{-k}$. For $k\ge k_0$ the largest atom
is at most $C_{k_0}D^{-k_0/2}$ by conditioning before the last $k_0$
steps. A displacement of norm at most $s\le k$ requires at least
$(k-s)/2$ canceling pairs and thus has probability at most
$C_k D^{-(k-s)/2}$ for fixed $k$, without prescribing its location.

\subsubsection{The long blocks}
Fix a small constant $\eta>0$ and let $N=\lfloor\eta D^2\rfloor$.
Call a path vertex \emph{bad} if it is adjacent to a vertex of
the same path at a nonconsecutive time.
A block is an $N$-step nonbacktracking walk from zero conditioned
on the following requirements.
\begin{enumerate}
\item The final height lies in $[1,5/4]\sqrt N$ and all heights lie
in $[-1/8,11/8]\sqrt N$.
\item The path is simple, and positions at least $100$ steps apart
are at distance greater than $80$.
\item There are at most $C_*D$ bad vertices.
\end{enumerate}

\begin{lemma}\label{lem:good}
For suitable fixed $\eta>0$ and $C_*<\infty$ the conditioning event
has probability at least $c>0$ for all sufficiently large $D$.
\end{lemma}
\begin{proof}
The height increments form a symmetric two-state Markov chain
which repeats its current sign with probability
$(1+(D-1)^{-1})/2$. If $R$ is the likelihood ratio of independent
fair signs relative to this chain, then
\[
 \E R^2=(1-(D-1)^{-2})^{1-N}=O(1)
\]
uniformly for $\eta\le1$, by conditioning on successive signs.
The probability of the height requirement under independent signs
is bounded below for large $N$, by the invariance principle
\cite{Billingsley} and the positive Brownian probability of a small
uniform neighborhood of the line $s\mapsto9s/8$ on $[0,1]$.
Cauchy--Schwarz gives a uniform positive lower bound for the
nonbacktracking probability.

For separations from $100$ to $199$, the chance of distance at
most $80$ for a specified pair of indices is $O(D^{-10})$ by
cancellation. For separations at least $200$ it is $O(D^{-20})$
by the last $200$ steps and the bound $O(D^{80})$ on a ball of
radius $80$. Even over all $O(N^2)$ pairs this costs $o(1)$.
For smaller separations a return needs at least four steps by
nonbacktracking and parity. By \eqref{eq:small} the probability of
any such return is $O(ND^{-2})=O(\eta)$. Choose $\eta$ small
compared with the height probability. A nonconsecutive adjacency
requires a separation of at least three. For separations below
$100$ the expected number of such pairs is $O(N/D)$ by cancellation,
and the contribution of larger separations is $o(1)$. Markov's
inequality with $C_*$ sufficiently large completes the proof.
\end{proof}

\subsubsection{Joining the blocks}
Sample independent blocks $B_1,B_2,\ldots$, recorded as increment
lists. Between $B_i$ and $B_{i+1}$ insert a bridge $R_i$ of
$64$ independent uniform steps, conditioned on the concatenation
$B_i R_i B_{i+1}$ being simple and satisfying
\begin{equation}\label{eq:spacing}
 \text{positions at least }164\text{ steps apart have distance }>6.
\end{equation}
Concatenation translates the next piece to start at the last point
of the preceding one. Given all the blocks, sample the bridges
independently.

\begin{lemma}\label{lem:bridge}
For every pair of blocks the acceptance probability of a bridge is
$1-O(D^{-1})$. The resulting infinite path is simple, tends to
infinity and satisfies \eqref{eq:spacing}. Every unit $B_iR_i$,
of length $U=N+64$, contains at most $C D$ vertices bad in the
whole path. Every height interval of length $C'\sqrt N$ meets at
most $C''(C')$ units.
\end{lemma}
\begin{proof}
The unconstrained bridge has a self-intersection with probability
$O(D^{-1})$ by \eqref{eq:small}. For a collision with the preceding
block, only its last $100$ positions need be considered since the
bridge has length $64$ and the block has the stated separation
property at distance $80$. Each nonempty bridge prefix hits any
specified displacement with probability $O(D^{-1})$. The argument
at the following block uses reversed suffixes. The distance in
\eqref{eq:spacing} holds automatically between a block and the
adjoining bridge, since $80-64>6$ and $164=100+64$.
For a given vertex in each block, a distance at most $6$ requires
the bridge displacement to lie in a specified ball of radius $6$,
with probability $O(D^6D^{-32})$ by \eqref{eq:small}. There are
$O(D^4)$ pairs. This proves acceptance.

The initial heights of consecutive blocks increase by at least
$\sqrt N-64$. Relative to its start, each block has height range
inside $[-1/8,11/8]\sqrt N$, and its following bridge lies in
$[\sqrt N-64,5\sqrt N/4+64]$. For large $D$ the bridge lies
inside the same height interval as allowed for the block. Thus
nonadjacent units are separated by more than $6$ in height.
For adjacent units, the pairs outside the tested concatenation
lie in the first unit and the bridge of the next. Their heights
differ by at least $2\sqrt N-128-(11/8)\sqrt N>6$.
This proves simplicity, escape, \eqref{eq:spacing} and the bound
on units meeting a height interval. By \eqref{eq:spacing} only
the first and last $164$ positions in a block can acquire a new
nonconsecutive adjacency. Counting the bridge vertices as well
gives the assertion on bad vertices.
\end{proof}

Write $\mathcal G$ for the set of paths produced by these rules.
By the height bound the number of edges of $P\in\mathcal G$,
counted in both orientations, whose tail is within distance $g$
of any specified site is at most
\begin{equation}\label{eq:volume}
 C D^2(g+1).
\end{equation}
Indeed, partition the corresponding height interval into intervals
of length $\sqrt N$ and use $U=O(D^2)$.

\subsubsection{Sums of bridge displacements}
Although the bridge law depends on its neighbors, its acceptance
probability gives a uniform estimate for long times.

\begin{lemma}\label{lem:fourier}
Conditional on all the blocks, the sum of the displacements of any
$m\ge1$ distinct bridges has largest atom at most $C(D/m)^{10}$.
\end{lemma}
\begin{proof}
Consider one bridge. For a coordinate $j$, pair the two possibilities
$+e_j,-e_j$ for its first step, leaving the remaining $63$
independent steps identical. Call $j$ exceptional if fewer than
half the suffixes accept both choices. Since the overall rejection
probability is $O(D^{-1})$, at most a constant number of coordinates
are exceptional. For $\theta\in[-\pi,\pi]^d$, let $\phi(\theta)$
be the characteristic function of the accepted displacement.
Each doubly accepted pair replaces two unit moduli, in the triangle
inequality, by $2|\cos\theta_j|$. Dividing by the acceptance
probability and using $1-|\cos u|\ge\tfrac12\sin^2u$ gives
\[
 |\phi(\theta)|\le1-\frac cD
               \sum_{j\ \mathrm{nonexceptional}}\sin^2\theta_j.
\]
Across the $m$ bridges there are $O(m)$ exceptional occurrences.
For large $d$ choose $20$ coordinates $J$ each nonexceptional at
least $m/2$ times. Conditional independence bounds the modulus
of the product by
$\exp[-cm\sum_{j\in J}\sin^2\theta_j/D]$ with a smaller $c$.
Fourier inversion and
\[
 (2\pi)^{-1}\int_{-\pi}^{\pi}\exp[-a\sin^2 u]\,du
 \le C a^{-1/2}\qquad(a>0)
\]
prove the claim, the integral bound following by comparison with
a Gaussian near the zeros of the sine.
\end{proof}

\subsection{Summing the contacts}
\label{sec:contacts}

Fix $P\in\mathcal G$ and sample $Q$ according to the construction.
Let $\vec E(P)$ contain both orientations of every edge of $P$.
A mark $(n,e)$ requires the $n$th step of $Q$ to traverse
$e\in\vec E(P)$ in that orientation. For $p\in(0,1)$ set
$z=p^{-1}-1$. Simplicity and the binomial expansion give
\begin{equation}\label{eq:series}
 \E p^{-I(P,Q)}
 =1+\sum_{k\ge1} z^k
       \sum_{1\le n_1<\cdots<n_k}
       \ \sum_{e_1,\ldots,e_k}
       \PP\big((n_i,e_i)\text{ hold for all }i\big),
\end{equation}
where the inner sum uses distinct underlying edges. One can first
stop $Q$ at a deterministic time and then use monotone convergence.
Call a list feasible if some $Q\in\mathcal G$ realizes it.

\subsubsection{Separating the gaps}
Write $g_1=n_1$ and $g_i=n_i-n_{i-1}$ for $i\ge2$.
Gaps of length at most $10U$ are short, the others long.
Separate the marks into runs at the long gaps $g_i$, $i\ge2$.
Thus a run includes its first mark and all its subsequent marks
until a long gap. Activate the units containing the steps from
the first to the last mark of each run, inclusive. A unit is active
even when only its bridge meets this interval. If there are
$r$ runs and $m$ active units then
\begin{equation}\label{eq:m}
 m\le 2r+\sum_{i\ge2:\,g_i\ \mathrm{short}}g_i/U .
\end{equation}

Let $K_g(e,f)$ be the probability that a nonbacktracking walk
which has just traversed $e$ traverses $f$ on its $g$th further step.
For a long gap define
\[
 s_g=\begin{cases}
 D^{-40} & 10U<g\le D^8,\\
 (D^3/g)^{10}&g>D^8 .
 \end{cases}
\]

\begin{lemma}\label{lem:lists}
The probability of a prescribed nonempty list of marks is at most
\begin{equation}\label{eq:list}
 C^m\prod_{i:\,g_i\ \mathrm{long}} s_{g_i}
 \prod_{i\ge2:\,g_i\ \mathrm{short}} K_{g_i}(e_{i-1},e_i).
\end{equation}
\end{lemma}
\begin{proof}
Work with increment lists, so that displacements across disjoint
time intervals involve disjoint steps. Within each run require
the direction of its first marked step and the subsequent marked
edges relative to that step. For the start of each run following
a long gap require in addition the displacement from the head of
the preceding mark to the head of this first mark. In the case
$g_1>10U$ take the origin as the preceding location. Discard any
absolute location constraint at a first mark with $g_1\le10U$.

The following changes of measure separate these requirements.
For each active block and, in each gap $10U<g\le D^8$, one whole
block well inside the gap, replace the block law by unconditioned
nonbacktracking steps. Replace both bridges incident to every
such block, when present, by independent uniform steps. Choose
the interior blocks with both incident bridges strictly between
the marked steps and outside active units, possible since $g>10U$.
The number of replacements is $O(m)$ since every run activates
at least one unit. Each costs a bounded density factor by
Lemmas~\ref{lem:good} and~\ref{lem:bridge}. Formally, in the joint
density of blocks and bridges first bound the conditional densities
of the selected bridges, then bound the selected block densities.
No remaining bridge depends on a replaced block. Retain within
each run the restriction of no immediate reversals from its
first marked step through its last, including both steps. This
holds on the original event.

For each gap $10U<g\le D^8$ reserve its chosen interior block.
For each gap $g>D^8$ reserve at least $cg/U$ whole unreplaced
bridges strictly inside it, away from the adjacent active units.
Condition on every other increment. The reserved lists are
independent, since the reserved blocks are free and all blocks
incident to the reserved bridges are fixed. Each prescribed long
displacement fixes the sum of its own reserved increments. Its
conditional probability is at most $C D^{-40}$ for a reserved
block by the last $80$ steps, or $C(DU/g)^{10}$ for the bridges
by Lemma~\ref{lem:fourier}. These bounds multiply, and the constants
are absorbed in $C^m$.

It remains to bound the relative requirements within the runs.
The active units are independent under the replacement law.
On nonreversing strings from first to last mark of a run their
increment probabilities are bounded by those of one uninterrupted
nonbacktracking walk with a uniform first step. Indeed each reset
to a uniform direction costs a factor $(D-1)/D$ relative to a
permitted nonbacktracking step, and the first direction in a
substring is uniform by symmetry. Ignore the probability of the
first direction after using it to start the walk. The Markov
property gives exactly the product of the short-gap transitions
in \eqref{eq:list}.
\end{proof}

\subsubsection{The local transition sum}
Write $b(e)=1$ if the head of $e$ is bad in $P$, and $0$ otherwise.

\begin{lemma}\label{lem:rows}
There is a fixed $B>0$ such that for every fixed $A>0$,
uniformly in $P$ and $e\in\vec E(P)$,
\begin{equation}\label{eq:rows}
 e^{-B b(e)/D}
 \sum_{g=1}^{10U} e^{Ag/U}\sum_{f\in\vec E(P)} K_g(e,f)
 \le \frac1{D-1}+\frac1{(D-1)^2}+O_A(D^{-3}).
\end{equation}
\end{lemma}
\begin{proof}
Put $v$ equal to the head of $e$. For $g=1$ at most one
continuation is possible, giving $1/(D-1)$. For $g=2$ the
intermediate site must belong to $P$. Among the consecutive
neighbors of $v$ along $P$ at most one is permitted, and from
there at most one next step on $P$ is permitted. Other neighboring
sites on $P$ occur only for $b(e)=1$ and there are at most $328$
by \eqref{eq:spacing}. From each there are at most two choices of
$f$. Thus this row sum is at most
$(1+656b(e))/(D-1)^2$.

For $3\le g\le7$, only $O(1)$ sites on $P$ can be tails of $f$,
by \eqref{eq:spacing} within distance six of $v$. The probability
of reaching any such site in $g-1$ steps is $O(D^{-2})$ by
\eqref{eq:small}. Here two steps cannot return, and three steps
have nonzero displacement by parity. The prescribed final step
costs at most $1/(D-1)$.
For $8\le g\le40$ there are $O(D^2)$ candidate edges by
\eqref{eq:volume}, each with probability $O(D^{-4})$ of reaching
its tail, by \eqref{eq:small} and parity. Again the final step
costs at most $1/(D-1)$. For $41\le g\le10U$ use the last $40$
steps before that final step, giving $O(D^{-20})$ per tail, and
sum over $O(D^4)$ candidate edges per gap and $O(D^2)$ gaps.

The factor $e^{Ag/U}$ is bounded by $e^{10A}$ and is
$1+O_A(D^{-2})$ for $g=1,2$. Taking $B>656$ absorbs the extra
term at $g=2$ into the reduction of the first term. This gives
\eqref{eq:rows}.
\end{proof}

\subsubsection{Paying for the conditioning}
For a feasible list each active unit of $Q$ has its heights in
an interval of length $O(\sqrt N)$ and so meets only $O(1)$ units
of $P$, by Lemma~\ref{lem:bridge}. In these units of $P$ there
are $O(D)$ bad vertices. Each such vertex is the head of at most
two distinct marked edges. Therefore
\[
 \sum_i b(e_i)\le C_0 D m .
\]
Insert the factors $e^{-B b(e_{i-1})/D}$ before every transition
with $i\ge2$. Their reciprocal product times the factor $C^m$
in \eqref{eq:list} is at most $e^{Am}$, where $A$ is fixed
after choosing $B$. By \eqref{eq:m} this costs $e^{2A}$ per
run and $e^{Ag_i/U}$ per short transition. This estimate is made
before dropping feasibility and distinctness in the sum.

Thus we can bound the list probability by a first factor and a
product of nonnegative transition weights. For the first factor
use $e^{2A}$ times $1$ or $s_{g_1}$ according as the first gap is
short or long. Restrict the first tail to distance at most $g_1$
from zero. For a short transition use the summand of \eqref{eq:rows}
including the factor in front of the sum. For a long transition
use $e^{2A}s_g$ and require the next tail to be within distance
$g$ of the previous head. This last bound discards a factor at
most one. By \eqref{eq:volume}, the total weight of long
transitions out of any edge is at most
\[
 C_A\sum_{g>10U}D^2(g+1)s_g
 \le C_A\left(D^{2+16-40}+D^{32}\sum_{g>D^8}g^{-9}\right)
 =o(D^{-3}).
\]
The sum of the first factors is finite, bounded by a number $F_D$
independent of $P$. By \eqref{eq:rows} the sum of the transition
weights out of each edge is bounded by
\[
 R_D=(D-1)^{-1}+(D-1)^{-2}+C_1D^{-3}
\]
with a fixed $C_1$. Summing successively in \eqref{eq:series} gives
\[
 \E p^{-I(P,Q)}\le 1+F_D z\sum_{j\ge0}(zR_D)^j.
\]
For $p=(D-1)^{-1}+CD^{-3}$ with $C>C_1$ and large $D$ we have
$p/(1-p)\ge p+p^2>R_D$. Hence $zR_D<1$, proving
Theorem~\ref{thm:upper} and completing Theorem~\ref{thm:lattice}.

Indeed, Theorem~\ref{thm:upper} gives
$\pe\le(D-1)^{-1}+CD^{-3}$ by integrating over $P$.
Theorem~\ref{thm:signed} and \eqref{eq:mono} give the lower bound
for $\ps$. Since $\pc\ge(D-1)^{-1}$,
\[
 cD^{-3}\le\ps-\pc\le\pe-\pc\le CD^{-3}.
\]
This proves Theorem~\ref{ext:scale}. The explicit bound in
Theorem~\ref{thm:lattice} follows from Proposition~\ref{prop:three}.

\section{When the intersection method is exact}
\label{sec:cut}

For Theorem~\ref{ext:trees} we prove an exponential lower
bound on the signed second moment whenever the graph has a
cycle. It remains to cover the case where deleting a vertex can
disconnect the graph.

\begin{theorem}\label{thm:transitive}
On every infinite connected vertex-transitive graph of finite
degree with $\pc<1$,
\[
 \ps=\pc\quad\Longleftrightarrow\quad\pe=\pc
 \quad\Longleftrightarrow\quad G\text{ is a tree}.
\]
If $G$ contains a cycle there are $p>\pc$ and $c,C>0$ such that
$\cE_p(a)\ge c\exp(Cn)$ for every $n\ge2$ and real $a$ of sum
one on $\cP_n$.
\end{theorem}

We prove Theorem~\ref{thm:transitive}. The tree case follows from
the uniform ray and the inequalities $\pc\le\ps\le\pe$.
If there are no cut vertices, Theorem~\ref{thm:signed} and
\cite[Theorem~1.1]{DCT} give the assertion. Suppose henceforth that
$G$ has both a cycle and a cut vertex. By transitivity every vertex
is a cut vertex.

\subsection{The matrix on incidences}
Use the usual blocks, including bridges as single-edge blocks.
Edges belong to unique blocks, and the incidence graph of vertices
and blocks is a tree. In a block other than a bridge any two vertices
lie on a common finite cycle. These facts hold for infinite graphs
as well. For example, one can form the edge classes by putting two
edges together if they lie on a common cycle. Transitivity of this
relation for distinct edges follows by taking the finite union of
two cycles sharing an edge, which is 2-connected. Distinct classes
meet in at most one vertex, and a cycle of incident classes would
give a cycle using several classes. For the latter assertion, take
a shortest incidence cycle and join successive shared vertices by
paths within each class. See also \cite{GW} on the structure of
transitive graphs of connectivity one.

A type is an orbit of incident pairs $(v,B)$, with $v$ a vertex
of the block $B$, under graph automorphisms. There are finitely
many types since each occurs at the root. Write $d_j$ for the number
of blocks at any given vertex of type $j$ there, so $\sum_j d_j\ge2$.
Given an incidence $(v,B)$ of type $j$, define
\begin{align*}
 \tau_{B,p}(v,w)&=\PP_p(v\leftrightarrow w\text{ within }B),\\
 L_{jk}(p)&=\sum_{\substack{w\in B\setminus\{v\}\\
                           (w,B)\ \text{of type }k}}\tau_{B,p}(v,w),\\
 M_{ik}(p)&=\sum_j(d_j-\ind_{\{i=j\}})L_{jk}(p).
\end{align*}
This last row gives the expected counts by arrival type after
passing through one more block, excluding the block of arrival
of type $i$. Such matrices are familiar from percolation on free
products and tree-like graphs \cite{Koz,Spa}. We give the estimates
needed here to handle infinite blocks and possibly reducible matrices.

At $p<\pc$ the susceptibility on $G$ is finite by
\cite[Theorem~1.1]{DCT}. All entries are finite, and the sum over
$\ell\ge1$ of any row sum of $M(p)^\ell$ is finite. In fact each
term counts in expectation the reached vertices at block depth
$\ell$, starting with the indicated block forbidden. The incidence
tree gives unique routes, and connection probabilities along
successive blocks multiply by independence. In particular the
spectral radius $\rho(M(p))$ is less than one.

At $p=\pc$ every $L_{jk}$ is still finite. Only an infinite block
needs consideration. Within it every type that occurs does so
infinitely often. Otherwise distance within that block from a
finite nonempty orbit would be unbounded and constant on each of
finitely many orbits of its stabilizer. Consider a positive
$L_{jk}$ from this block and choose $i$ with
$d_j-\ind_{\{i=j\}}\ge1$. Then $M_{ik}\ge L_{jk}$. If $i\ne k$,
also $M_{ki}>0$ at every positive density. Indeed, when type $i$
occurs in the same block orbit, depart by type $i$ and reach another
vertex of type $i$. Otherwise take any block with a vertex of type
$i$ and depart from a different vertex of that block, whose type
cannot be $k$. Thus $M_{ik}$ lies on a positive matrix cycle of
length at most two. Its weight stays bounded as $p\uparrow\pc$,
since any cycle product is at most the spectral radius to the
cycle length and the return factor, if needed, is bounded below.
Finite path witnesses and monotone convergence identify the limits
with the entries at $\pc$. By continuity of the spectral radius,
\begin{equation}\label{eq:radius}
 \rho(M(\pc))\le1 .
\end{equation}

\subsection{A uniform tail estimate within blocks}
For some $\sigma>0$ and $p_0>\pc$,
\begin{equation}\label{eq:tail}
 \sup_{B,v\in B}\ \sum_{w\in B}
 e^{\sigma d_B(v,w)}\tau_{B,p_0}(v,w)<\infty ,
\end{equation}
where $d_B$ is distance within $B$. To prove this, use the finite
row sums of $L(\pc)$ and the finite number of types to choose $R$
so large that at $\pc$ the expected number of vertices reached
from $v$ on the sphere of radius $R$ within the closed $R$-ball
of $B$ is less than $1/2$, uniformly. These finite-volume estimates
remain below some $\alpha<1$ at $p_0>\pc$ sufficiently close,
with $p_0<1$.

At $p_0$ let $F_m(s)$ be the supremum, over blocks, starting
vertices and subgraphs of the block of at most $m$ vertices
containing the start, of the expected number reached within the
subgraph at $d_B$-distance at least $s$. Then
\[
 F_m(s+R)\le\alpha F_m(s)\qquad (s\ge0).
\]
Explore the cluster in the subgraph from the start, exposing
edges only from reached vertices strictly inside the $R$-ball
and stopping each exploration branch on its sphere. On an open
path to distance at least $s+R$, take the last vertex in the
explored interior. Its successor belongs to the sphere, for
every open neighbor strictly inside the ball was explored. The
successor was therefore reached. The remaining path, possibly
empty, avoids the explored interior and uses only unexamined
edges, since every examined edge has an endpoint in that interior.
Given the exploration, the unexamined edges retain their
independent law. From each reached
sphere vertex their expected contribution is at most $F_m(s)$
by the triangle inequality. This proves the recursion.
In particular $F_m(0)\le C_R+\alpha F_m(0)$, with $C_R$ a
uniform bound on the ball size. Iterate, let $m$ tend to infinity,
and take $e^{\sigma R}\alpha<1$ to obtain \eqref{eq:tail}.
Each two-point function is continuous for $p\le p_0$ since the
error of restricting to a large ball is bounded by the probability
of reaching its boundary. The same continuity holds for the
weighted sums with $0\le\sigma'\le\sigma$ by domination.

\subsection{A variation on an isolated cycle}
Root the incidence tree at $o$, so each block $B$ has an entrance
vertex $v$. Leave a bridge at its independent law.
In any other block choose a finite cycle through $v$, writing $C$
for its edge set. Under ordinary percolation of density
$p\in[\pc,p_0]$ within $B$ let $\Omega_S$, for $S\subseteq C$,
be the event that precisely $S$ is open on $C$ and every other
edge of $B$ incident to a cycle vertex is closed. Define
\[
 H=\sum_{S\subseteq C}(-1)^{|C|-|S|}
       \frac{\ind_{\Omega_S}}{\PP_p(\Omega_S)} .
\]
Then $\E_p H=0$ by cancellation. For every nonempty simple path
$P$ in $B$ starting at $v$, we have
\begin{equation}\label{eq:cycle}
 \E_p[H\ind_{\{P\text{ open}\}}]=0.
\end{equation}
Indeed, on the indicated events the path must stay on the cycle
to be open. It omits at least one cycle edge, and summing over
the state of that edge gives zero. In contrast, for $w\ne v$ on
the cycle,
\[
 \E_p[H\ind_{\{v\leftrightarrow w\}}]=-1 .
\]
On these events the connection uses one of two complementary
arcs. Each arc alone has zero signed mass, and their intersection
has signed mass one. For $w$ outside the cycle the expectation
is zero.

For a small fixed $\epsilon>0$ use the density
\[
 (1+\epsilon H)^2-
 \epsilon^2\E_p[H^2]\frac{\ind_{\Omega_\emptyset}}{\PP_p(\Omega_\emptyset)}
\]
relative to the ordinary law, and use the variable
$p^{-|E(P)|}\ind_{\{P\text{ open}\}}/(1+\epsilon H)$ for a
nonempty traversal $P$. The density integrates to one and both
it and $1+\epsilon H$ are positive for small $\epsilon$ uniformly
on the compact interval of $p$. On $\Omega_\emptyset$ the entrance
is isolated. By \eqref{eq:cycle} the mean is one, and cancellation
in the product gives the exact inner product $p^{-I(P,Q)}$.
Missed blocks contribute the constant one. The probability of
reaching any other cycle vertex from $v$ drops by
$2\epsilon-O(\epsilon^2)$, while reaching any vertex off the cycle
has unchanged probability.

For each nonbridge entrance type $j$ take a representative
incidence $(v,B)$. For every $k$ with $L_{jk}>0$, choose
$w\in B\setminus\{v\}$ of type $k$ in $B$, even when $k=j$.
Take a cycle through $v$ and $w$.
Use a uniform mixture over this list, retaining the cycle choice
in the probability space. Transport the rule to every entrance
of that type, and make choices independently over blocks.
Only finitely many representative cycles are used, so the same
$\epsilon$ works throughout. The moment identities hold conditionally
on each cycle choice. The modified sums $\widehat L_{jk}(p)$ are
continuous on $[\pc,p_0]$ by \eqref{eq:tail} and the finite
continuous changes. They decrease strictly for every positive
entry from a nonbridge entrance.

\subsection{Strict contraction}
Form $\widehat M$ using $\widehat L$. If all blocks are cyclic,
each positive entry of $M(\pc)$ drops strictly, so
$\widehat M(\pc)\le(1-c)M(\pc)$ entrywise for some $c>0$.
If both bridges and cyclic blocks occur, $M(\pc)$ is irreducible.
Indeed any type can lead to any type from a different block orbit
in one step, by entering a block of the desired orbit at another
vertex. There are at least two such orbits. At least one matrix
entry decreases since there is an allowed departure through a
cyclic block. In both cases Perron--Frobenius comparison and
\eqref{eq:radius} give $\rho(\widehat M(\pc))<1$.

Multiply each summand for $(v,w)$ in $\widehat L$ by
$e^{s d_B(v,w)}$ to form the corresponding weighted matrix
$\widehat M(p,s)$. By \eqref{eq:tail} and continuity we can fix
$p>\pc$ and $s>0$ with $\rho(\widehat M(p,s))<1$.
Under the modified independent block laws,
\[
 \E\sum_{w:\,o\leftrightarrow w}e^{s d_G(o,w)}<\infty .
\]
Indeed, sum over block routes from the root, using the sum of
within-block distances as an upper bound on $d_G(o,w)$.
The first step uses the finite row obtained by allowing all blocks
at the root. The remaining sum is bounded by the convergent
matrix series $\sum_{\ell\ge0}\widehat M(p,s)^\ell$.

Thus the modified probability of reaching $S_n$ is at most
$C e^{-sn}$. Every simple path from $o$ traverses each visited block
in a single segment from its entrance, by the incidence tree.
The products of its local variables have mean one and joint
moments $p^{-I(P,Q)}$. Applying Cauchy--Schwarz to the signed
mixture as in Lemma~\ref{lem:transfer} proves
Theorem~\ref{thm:transitive}.

The equivalences in Theorem~\ref{thm:transitive} give
Theorem~\ref{ext:trees}.

\section{Discussion}\label{sec:discussion}

\subsection{Mathematical implications and limitations}

The obstacle is the information contained in a second
moment. Two experiments can give the same mean for each
weighted route and the same mean product for each pair of
routes while assigning very different probabilities to a
connection. Negative coefficients still use only these
means and products. The obstruction applies to linear
combinations of normalized indicators of simple paths
stopped at a sphere. It does not address arbitrary functions
of the open edges.

The loss on the lattice has the same order as the first
correction to the tree threshold. The classification
explains why cycles matter even when a graph has cut
vertices. Transitivity makes the obstruction recur along
the graph.

\subsection{Open questions and promising directions}

Can signed weights give $\ps<\pe$ in any dimension? The
orders of the two gaps coincide, so a separation needs more
than the present estimates. In the local comparison one may
choose $h_F$ using information available earlier in the
exposure, provided the masses and $s_S$ stay positive.
Integrating the stars in reverse order removes the local
factors by Lemma~\ref{lem:gram}. Optimizing these choices
on finite neighborhoods could test whether cancellations
change the best attainable rate.

Which infinite connected graphs of bounded degree with
$\pc<1$ and finitely many vertex orbits satisfy $\pe=\pc$?
Theorem~\ref{thm:transitive} uses transitivity to obtain
finitely many block types. With several orbits, a cycle
could lie in a finite subgraph attached at a single vertex.
A simple path from outside that subgraph to infinity cannot
use the cycle. A classification would need to identify which
blocks can repeatedly supply detours.

\subsection{AI usage}

Generative AI (OpenAI Codex, GPT-6) assisted with the
literature search, path comparisons, estimates in high
dimensions, writing, Lean proofs and tests. Separate AI reviews
examined the comparisons and checked the correspondence with
the formal statements. No human verification is claimed.

\subsection{Lean formalization}

The Lean~4 library \texttt{StarGap}~\cite{leanStarGap} proves
the strict lower bound $\pc<\pe$ in the main theorem for
$d\ge2$ given $0<\pc<1$. The upper bound $\pe<1$ for $d\ge3$
comes from~\cite{BPP}. The declaration
\texttt{latticeGap} uses Proposition~\ref{prop:square}, the
finite-region definition following \eqref{eq:abelian} and an
infimum over measurable samplers of paths of infinite range.
Every Borel law in the question is such a sampler on its own
path space. Coordinate singletons are measurable and suffice
because each time has only finitely many possible locations.
The declaration \texttt{threeGap} proves $\pe\ge\pc+10^{-6}$
given $1/5\le\pc\le1/2$, using \texttt{threeSigned}.

The formal proofs include the signed finite comparison
\eqref{eq:abelian}, the local identities, the weighted count
in Lemma~\ref{lem:square} given the preimage estimates, a finite
block and bridge law, the contact series bound given transition
estimates and the variation on an isolated cycle for finite laws.
The passage to $\ps$, the high-dimensional estimates, the general
detour argument and the classification of transitive graphs
are arguments in the text.

The identification of the finite-region threshold with the
usual bond threshold uses exhaustion in the text. Finite
calculations independently test the local identities and the
lattice geometry.

\end{document}